\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Thresholds of local sums on bounded-degree graphs have majority-of-majority approximations of polynomial size for each fixed degree and error, under every product law},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\Var}{\mathrm{Var}}
\newcommand{\Inf}{\mathrm{Inf}}
\newcommand{\act}{\mathrm{act}}
\newcommand{\supp}{\mathrm{supp}}
\title{Thresholds of local sums on bounded-degree graphs have majority-of-majority approximations of polynomial size for each fixed degree and error, under every product law}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $Y_1,\dots,Y_N$ be independent random variables, each taking at most $s$ values encoded in bits, and let $S=\sum_{g=1}^tV_g$ be a sum of arbitrary real functions, each depending on at most $k$ of the $Y_i$, such that each $Y_i$ shares a function with at most $D$ others (for instance, the energy of a spin system on a graph of maximum degree $D$). We prove that for every $\varepsilon\in(0,1/2]$ and every real $\theta$ the threshold $[S\ge\theta]$ agrees, except with probability $\varepsilon$, with an integer-weighted threshold of at most $2^{N_c+3}N^{N_c+2}s^{(D+1)N_c}$ ANDs and ORs of literals, counted with multiplicity (and so with a depth-two circuit of majority gates of at most twice this size), where $N_c=O((D^2+1)/\varepsilon^3)$ with an absolute constant in the $O$. No bound on the probabilities of the values or on the range of the $V_g$ is assumed. For fixed $s$ the size improves to $C(k,D,s,\varepsilon)\,t^3$, and if every value has probability at least $\alpha$, no degree bound is needed and $C(k,\alpha,\varepsilon)\,t^2$ gates suffice. The first bound comes from the Kolmogorov--Rogozin inequality, telescoping against an independent copy, and inclusion--exclusion over the few large terms.
\end{abstract}

\section{Introduction}

Polynomial threshold functions of bounded degree on the uniform cube $\{-1,1\}^n$ have low-weight integer approximators: Diakonikolas, Servedio, Tan and Wan~\cite{DSTW14} proved that for constants $d$ and $\varepsilon>0$ every degree-$d$ polynomial threshold function agrees with a polynomial threshold function of constant degree and integer weights of total magnitude $O(n^d)$ on all but an $\varepsilon$ fraction of the cube. Such an approximator is a majority vote of ANDs of literals with $O(n^d)$ inputs (writing each monomial as a signed sum of the $2^d$ indicators of assignments to its variables, each an AND of literals, multiplies the total weight by at most $2^d$). This note proves statements of the same kind for thresholds of sums of local functions of independent random variables, each taking at most $s$ values, under a product law in which (in Theorems~\ref{thm:main} and~\ref{thm:bit}) a value may have arbitrarily small probability. A polynomial-size MAJ$\circ$MAJ circuit (defined below) is a depth-two threshold circuit with polynomially bounded integer weights, so such an approximation says that, outside an event of probability at most $\varepsilon$, whether $S$ reaches $\theta$ is decided by an integer vote of polynomial total weight over tests that each read a number of cells bounded independently of $N$.

\paragraph{Setting.} \emph{Cells} are independent random variables $Y_1,\dots,Y_N$ ($N\ge1$); $Y_i$ takes values in a set $\Omega_i\subseteq\{0,1\}^{b_i}$ of bit strings, its \emph{support}: every element of $\Omega_i$ has positive probability, and $\Pr[Y_i\notin\Omega_i]=0$. The law of $Y=(Y_1,\dots,Y_N)$ is the product of the laws $\pi_i$ of the cells; nothing else is assumed about the $\pi_i$. A \emph{local sum} of arity $k$ is $S(Y)=\sum_{g=1}^tV_g(Y_{e(g)})$ with $e(g)\subseteq[N]$, $|e(g)|\le k$, and arbitrary real functions $V_g$; we assume each cell lies in some $e(g)$ (cells read by no $V_g$ can be dropped), so $N\le kt$. Its \emph{interaction graph} $H$ has vertex set $[N]$ and $i\sim j$ if $i\ne j$ and $\{i,j\}\subseteq e(g)$ for some $g$. A \emph{MAJ$\circ$MAJ circuit} reads the bits of all cells; each bottom gate is an AND or an OR of literals (bits or negated bits), and the output is $1$ exactly when at least $T$ of the bottom gates output $1$, for an integer $T$, where a bottom gate may be counted several times. (So the circuit is an integer-weighted threshold of ANDs and ORs of literals, its size being the total weight; counting a bottom gate several times plays the role of an integer weight, Lemma~\ref{lem:circ}. It is also a majority-of-majorities circuit up to a factor $2$ in size, whence the name: an AND (OR) of $m\ge1$ literals is the majority of these literals and $m-1$ constants $0$ ($1$), and replacing $T$ by $T_0=\min(W+1,\max(0,T))$ (which changes nothing) and adding $2T_0-W-1$ constant-$0$ bottom gates if this number is positive, and $W+1-2T_0$ constant-$1$ bottom gates otherwise (constants are the empty AND and the empty OR), turns the top gate into a strict majority with at most $W+1$ added gates, so a circuit of size $W$ gives a circuit of majority gates with at most $2W+1$ bottom gates.) Its \emph{size} is the number of bottom gates counted with multiplicity. Throughout, $[P]$ is $1$ if $P$ holds and $0$ otherwise.

Let $\Theta\ge1$ be a constant for which the Kolmogorov--Rogozin inequality (KR) of Section~\ref{sec:prelim} holds.

\begin{theorem}\label{thm:main}
Let $k,D\ge1$ be integers and $\varepsilon\in(0,1/2]$, and let $\Theta\ge1$ be the absolute constant of (KR) fixed above. Put $\chi=D^2+1$, $\varepsilon_1=\varepsilon/2$, $\Lambda_1=8\chi\max(\Theta^2/\varepsilon_1^2,\,1/\varepsilon_1)$ and $N_c=\lceil2\Lambda_1/\varepsilon_1\rceil$. For every integer $s\ge1$, every product law on $N\ge1$ cells with $|\Omega_i|\le s$ for all $i$, every local sum $S$ of arity $k$ whose interaction graph has maximum degree at most $D$, and every $\theta\in\R$, there is a MAJ$\circ$MAJ circuit $C$ of size at most $2^{N_c+3}N^{N_c+2}s^{(D+1)N_c}$ with $\Pr[C(Y)\ne[S(Y)\ge\theta]]\le\varepsilon$.
\end{theorem}

Since $\Theta\ge1$ and $\varepsilon\le1/2$, $\Lambda_1=32\chi\Theta^2/\varepsilon^2$ and $N_c=\lceil128(D^2+1)\Theta^2/\varepsilon^3\rceil$ (the constant $128$ is not optimized). The bound does not depend on $k$; indeed every $e(g)$ is a clique of $H$, so the degree bound already gives $|e(g)|\le D+1$. The proof gives size less than $2^{N_c+2}N^{N_c+2}s^{(D+1)N_c}$; the stated bound has the extra factor $2$ so that it also bounds the majority-gate version of the Setting (at most $2W+1$ bottom gates for size $W$). As $N\le kt$, the size is at most $2^{N_c+3}(kt)^{N_c+2}s^{(D+1)N_c}$; if every cell has at most $c\log_2n$ bits for some parameter $n\ge2$ (so $s\le n^c$), this is $2^{N_c+3}k^{N_c+2}\,t^{N_c+2}\,n^{c(D+1)N_c}$, a polynomial in $n$ and $t$ for fixed $k$, $D$, $c$ and $\varepsilon$.

\begin{corollary}\label{cor:spin}
Let $G=(V,E)$ be a graph on $n$ vertices of maximum degree at most $\Delta$, with $\Delta\ge1$, let $q\ge2$, and let $\mathcal H(\sigma)=\sum_{uv\in E}J_{uv}(\sigma_u,\sigma_v)+\sum_{u\in V}h_u(\sigma_u)$ for arbitrary real functions $J_{uv}$ on $[q]^2$ and $h_u$ on $[q]$, where each $\sigma_u\in[q]$ is written in $\lceil\log_2q\rceil$ bits. Let $\sigma$ have any product law on $[q]^V$. Then for every $\varepsilon\in(0,1/2]$ and $\theta\in\R$ some MAJ$\circ$MAJ circuit of size at most $2^{N_c+3}n^{N_c+2}q^{(\Delta+1)N_c}$ computes $[\mathcal H(\sigma)\ge\theta]$ except with probability at most $\varepsilon$, where $N_c$ is that of Theorem~\ref{thm:main} with $D=\Delta$.
\end{corollary}

Corollary~\ref{cor:spin} is Theorem~\ref{thm:main} with $k=2$, $D=\Delta$ and $s=q$: the cells are the spins, with $\Omega_u$ the support of the law of $\sigma_u$, so $|\Omega_u|\le q$; the gates are the $J_{uv}$ (arity $2$) and the $h_u$ (arity $1$); the interaction graph is a subgraph of $G$; and $N=n$, since every spin is read by its $h_u$ (a spin of constant value is a cell with one value).

When $s$ is fixed, the exponent of $t$ can be made $3$, independent of $\varepsilon$, at the price of a constant that grows quickly with $s$.

\begin{theorem}\label{thm:bit}
For all integers $k,D\ge1$, $s\ge2$ and every $\varepsilon\in(0,1/2]$ there is $C=C(k,D,s,\varepsilon)$ such that for every product law on cells with $|\Omega_i|\le s$, every local sum $S$ of $t\ge1$ functions of arity $k$ whose interaction graph has maximum degree at most $D$, and every $\theta\in\R$, some MAJ$\circ$MAJ circuit of size at most $C\,t^3$ computes $[S\ge\theta]$ except with probability at most $\varepsilon$.
\end{theorem}

When every value has probability bounded below, the degree bound can be dropped.

\begin{theorem}\label{thm:hc}
For every integer $k\ge1$ and all $\alpha,\varepsilon\in(0,1/2]$ there is $C^*=C^*(k,\alpha,\varepsilon)$ such that for every product law on cells in which every element of every support has probability at least $\alpha$, every local sum $S$ of $t\ge1$ functions of arity $k$ (with no condition on its interaction graph), and every $\theta\in\R$, some MAJ$\circ$MAJ circuit of size at most $C^*t^2$ computes $[S\ge\theta]$ except with probability at most $\varepsilon$.
\end{theorem}

Appendix~\ref{app:hc} gives an explicit $C^*$; for it, $\log_2C^*\ge(9/\alpha)^{3k}$ and $\log_2C^*=\alpha^{-O(k)}(k/\varepsilon)^{O(k)}$.

\paragraph{Scope.} The three statements are approximations under the given law: the circuit may err on a set of inputs of probability at most $\varepsilon$, and nothing is said about worst-case representations. The functions $V_g$ are arbitrary, so the range of $S$ and the ratio of its largest to smallest terms are unrestricted, and the law of each cell is arbitrary (in Theorems~\ref{thm:main} and~\ref{thm:bit} a value may have probability tending to $0$ with $N$). Independence of the cells is used. Theorems~\ref{thm:main} and~\ref{thm:bit} need the bounded interaction degree; Theorem~\ref{thm:hc} instead needs every probability to be at least $\alpha$. None of the three covers an unbounded interaction degree together with probabilities that are not bounded below (Question~\ref{q:open}). For the uniform law on single bits, Theorem~\ref{thm:bit} is weaker than~\cite{DSTW14}, which needs no degree bound; Theorem~\ref{thm:hc} is the argument of~\cite{DSTW14} carried to finite product spaces, and on the cube it is weaker than~\cite{DSTW14}: for a polynomial of degree $d$ with $t$ of order $n^d$ monomials its size bound is of order $n^{2d}$, against $O(n^d)$. All constants are far too large to be useful at any size one can test.

\paragraph{The idea.} For Theorem~\ref{thm:main}: (1) A distance-two coloring of $H$ has a color class whose cells no $V_g$ reads twice; conditioned on all other cells, $S$ is a sum of independent terms, one per cell of the class, and the Kolmogorov--Rogozin inequality bounds the probability that $S$ lies in a window of length $\rho$ by a quantity that tends to $0$ as the expected number of cells whose single-cell variation is spread at scale $\rho$ (the \emph{vertex activity}, Lemma~\ref{lem:vertac}) grows. (2) Telescoping $S$ from an independent copy $Y'$ to $Y$ one cell at a time (the copy is then fixed to a good value $y^0$) writes $S$ as a constant plus $N$ terms, each depending on at most $D+1$ cells; a term exceeds $\rho$ in absolute value with probability at most twice the corresponding part of the vertex activity, because the two samples $Y_i,Y'_i$ fall into one best window with probability at least $q^2$, where $q$ is the largest probability that a window of length $\rho$ contains $S$ as $Y_i$ varies with the other cells fixed (Lemma~\ref{lem:telcharge}). (3) At the scale $\rho_1$ where the vertex activity falls below a constant $\Lambda_1$, few terms exceed $\rho_1$, and, if $\rho_1>0$, $S$ is spread at scale $\rho_1/2$. The small terms are rounded to a grid; the large ones are read exactly, by an inclusion--exclusion over the sets of at most $N_c$ of them, which turns the threshold into an integer combination of ANDs (Lemma~\ref{lem:guard}). Theorem~\ref{thm:bit} rounds the large terms into a bounded number of cells instead of reading them exactly, using a bounded-mass cell construction for clusters of large terms whose values depend on their neighborhoods; the price is a dependence on $s$. Theorem~\ref{thm:hc} follows the route of~\cite{DSTW14} on a finite product space: a regularity lemma proved from $(2,4)$-hypercontractivity, the invariance principle at the regular leaves, and rounding at each leaf.

\paragraph{Proof map.} Lemma~\ref{lem:vertac} (vertex activity gives anti-concentration) is used by Theorems~\ref{thm:main} and~\ref{thm:bit}. Lemma~\ref{lem:telcharge} (heavy terms are rare) and Lemma~\ref{lem:guard} (an integer threshold of ANDs over few heavy terms) give Theorem~\ref{thm:main}. Lemmas~\ref{lem:charge}, \ref{lem:cl} and~\ref{lem:dephyb} (charging monomials to vertices, cluster bookkeeping, a hybrid bound for dependent clusters) give Theorem~\ref{thm:bit} in Appendix~\ref{app:bit}. Lemmas~\ref{lem:regprod}, \ref{lem:leafround} and~\ref{lem:treemerge} give Theorem~\ref{thm:hc} in Appendix~\ref{app:hc}. Lemma~\ref{lem:circ} turns each integer form into a circuit.

\paragraph{Credit and priority.} The Kolmogorov--Rogozin inequality is due to Kolmogorov, Rogozin~\cite{Rog61} and Kesten~\cite{Kes69}; we use it in the form of~\cite[eq.~(3.27)]{AGKW09}. Conditioning on all variables outside a set that no term reads twice and then applying an anti-concentration bound to the remaining independent sum is the device behind the Razborov--Viola bound~\cite{RV13} (stated as~\cite[Thm.~1.3]{MNV16}) for polynomials in Rademacher variables, where the set is a family of disjoint supports; here it is a distance-two color class. Replacing coordinates one at a time by an independent copy is related to Lindeberg's replacement method~\cite{Lin22}, to the resampling in the Efron--Stein inequality~\cite{ES81}, and to the hybrid argument of O'Donnell, Saks, Schramm and Servedio~\cite[proof of Thm.~3.1]{OSSS05}. Reading a bounded set of large terms exactly is the junta step of critical-index arguments~\cite{Ser07,DSTW14}, and rounding the remaining small terms under anti-concentration is as in~\cite[Lemma~22 of the arXiv version]{DS13}. The route of Appendix~\ref{app:hc} is that of~\cite{DSTW14}, with the critical index of~\cite{Ser07} (for linear forms, a regularity lemma under product distributions with bounded fourth moments is due to Gopalan, O'Donnell, Wu and Zuckerman~\cite{GOWZ10}), general hypercontractivity~\cite[Thm.~10.21]{OD14}, the invariance principle of Mossel, O'Donnell and Oleszkiewicz~\cite[Thm.~3.19]{MOO10} and the Carbery--Wright bound in the form~\cite[Cor.~3.23]{MOO10}. Weights of threshold functions are bounded by Muroga, Toda and Takasu~\cite{MTT61}. To our knowledge Theorems~\ref{thm:main}, \ref{thm:bit} and~\ref{thm:hc} are new beyond the uniform law on bits, where~\cite{DSTW14} gives better bounds.

\paragraph{Related bounds.} Diakonikolas and Servedio~\cite[Sect.~4]{DS13} give integer approximators of weight $\mathrm{poly}(n)\cdot2^{\tilde O(1/\varepsilon^2)}$~\cite[Sect.~4.2]{DS13} and, with a sketched proof, $\mathrm{poly}(n)\cdot2^{\tilde O(1/\varepsilon^{2/3})}$~\cite[Thm.~43]{DS13} for linear threshold functions under product distributions on $\{-1,1\}^n$ whose biases are bounded away from $0$ and $1$, and show that some (non-product) distributions require approximators of large weight~\cite[Sect.~4.4]{DS13}. The case $k=1$ of Theorem~\ref{thm:main} concerns depth-two circuits rather than a single threshold gate, and allows every product law on cells of at most $s$ values.

\section{Preliminaries}\label{sec:prelim}

For a real random variable $X$ and $\rho\ge0$ let $Q(X;\rho)=\sup_{x\in\R}\Pr[X\in[x,x+\rho]]$ be its \emph{concentration function}.

\paragraph{(KR) Kolmogorov--Rogozin inequality~\cite{Rog61,Kes69},~\cite[eq.~(3.27)]{AGKW09}.} There is an absolute constant $\Theta$ such that for independent real random variables $Z_1,\dots,Z_m$ and every $\rho>0$ with $\sum_j(1-Q(Z_j;\rho))>0$,
\[
Q(Z_1+\dots+Z_m;\rho)\le\Theta\Big(\sum_{j=1}^m\big(1-Q(Z_j;\rho)\big)\Big)^{-1/2}.
\]
Enlarging $\Theta$ keeps the inequality true, so we take $\Theta\ge1$.

\paragraph{Single-cell variation.} For a cell $i$ write $N(i)$ for its neighborhood in $H$ and $N[i]=N(i)\cup\{i\}$; for a set $X$ of cells, $N[X]=\bigcup_{i\in X}N[i]$ and $N(X)=N[X]\setminus X$. Every $V_g$ that reads $i$ reads only cells of $N[i]$, so for $x,x'\in\Omega_i$ the difference $S(x,y_{-i})-S(x',y_{-i})$ depends only on $(x,x',y_{N(i)})$. Fix $x_i'\in\Omega_i$ and, for a configuration $c$ of the cells in $N(i)$, put $g_{i,c}(x)=S(x,c,\cdot)-S(x'_i,c,\cdot)$. Let $Q_i(\rho)=Q(g_{i,Y_{N(i)}}(Y_i);\rho)$, the concentration function of $x\mapsto S(x,Y_{-i})$ under the law of $Y_i$ with the other cells fixed; it is a random variable depending on $Y_{N(i)}$ only, and does not depend on the choice of $x_i'$. The \emph{vertex activity} is
\[
A_1(\rho)=\sum_{i=1}^N\E\big[1-Q_i(\rho)\big].
\]
Each $Q_i(\rho)$ is, for each configuration of $Y_{N(i)}$, the maximum over the finitely many windows determined by the finitely many values of $g_{i,c}$; as a function of $\rho$ it is non-decreasing, and constant on each interval $[d,d')$ between consecutive distances $d<d'$ of values of $g_{i,c}$ (a closed window of length $\rho$ can cover two values at distance $d$ exactly when $\rho\ge d$). So $A_1$ is a non-increasing step function, constant on each interval of a finite partition of $[0,\infty)$ into intervals closed on the left, and $A_1(\rho)=0$ for all $\rho$ beyond the largest distance.

In words: given the values of its neighbors, $1-Q_i(\rho)$ is the probability that the value of $S$, as $Y_i$ alone varies, falls outside the best window of length $\rho$, and $A_1(\rho)$ sums the expectations of these probabilities over the cells, a measure of how many cells move $S$ at scale $\rho$. For example, if $S=\sum_iY_i$ with every $Y_i$ uniform on $\{0,1\}$, then $Q_i(\rho)=1/2$ and $A_1(\rho)=N/2$ for $0\le\rho<1$, while $Q_i(\rho)=1$ and $A_1(\rho)=0$ for $\rho\ge1$.

\begin{lemma}[integer forms to circuits]\label{lem:circ}
Let $A_1,\dots,A_m$ be ANDs of literals of the input bits, $w_1,\dots,w_m$ and $T$ integers. Then $[\sum_jw_jA_j\ge T]$ is computed by a MAJ$\circ$MAJ circuit of size $\sum_j|w_j|$.
\end{lemma}

\begin{proof}
For $w_j<0$ write $w_jA_j=|w_j|\,\neg A_j-|w_j|$, where $\neg A_j$ is an OR of literals. Then $[\sum_jw_jA_j\ge T]=[\sum_{w_j>0}w_jA_j+\sum_{w_j<0}|w_j|\neg A_j\ge T+\sum_{w_j<0}|w_j|]$; take $|w_j|$ copies of $A_j$ or $\neg A_j$.
\end{proof}

For a set $P$ of cells and $p\in\prod_{i\in P}\Omega_i$, the indicator $[Y_P=p]$ is an AND of literals of the bits of the cells in $P$. We call such an indicator a \emph{feature} on $P$.

\section{Vertex activity bounds the concentration function}\label{sec:vertac}

\begin{lemma}\label{lem:vertac}
Let the interaction graph have maximum degree at most $D$ and put $\chi=D^2+1$. For every $\rho>0$ with $A_1(\rho)>0$,
\[
Q(S;\rho)\le\Theta\sqrt{2\chi/A_1(\rho)}+4\chi/A_1(\rho).
\]
\end{lemma}

\begin{proof}
In the graph on $[N]$ joining two cells at distance at most $2$ in $H$, every vertex has degree at most $D+D(D-1)=D^2$, so it has a proper coloring with $\chi$ colors. Some color class $c$ has $\mu_c:=\sum_{i\in c}\E[1-Q_i(\rho)]\ge A_1(\rho)/\chi>0$. Fix the cells outside $c$, $Y_{-c}=y_{-c}$, and a configuration $a_c$ of the cells of $c$. Two cells of $c$ are not adjacent, so no $V_g$ reads two of them, and
\[
S(Y_c,y_{-c})=S(a_c,y_{-c})+\sum_{i\in c}W_i(Y_i),\qquad W_i(x)=S(x,a_{c\setminus i},y_{-c})-S(a_c,y_{-c}).
\]
The $W_i(Y_i)$, $i\in c$, are independent, and $W_i$ differs from $x\mapsto S(x,y_{-i})$ by a constant, so $1-Q(W_i(Y_i);\rho)=\beta_i:=1-Q_i(\rho)$ evaluated at $y_{N(i)}$. By (KR), $Q(S\mid Y_{-c}=y_{-c};\rho)\le\Theta(\sum_{i\in c}\beta_i)^{-1/2}$ when $\sum_{i\in c}\beta_i>0$. The $\beta_i\in[0,1]$ depend on the sets $N(i)$, $i\in c$, which are pairwise disjoint and disjoint from $c$ (cells of $c$ are at distance at least $3$), so they are independent and $\Var\sum_{i\in c}\beta_i\le\sum_{i\in c}\E\beta_i^2\le\mu_c$. By Chebyshev's inequality $\Pr[\sum_{i\in c}\beta_i<\mu_c/2]\le4/\mu_c$. For every window $J$ of length $\rho$,
\[
\Pr[S\in J]\le\E\big[Q(S\mid Y_{-c};\rho)\big]\le\Pr\Big[\sum_{i\in c}\beta_i<\frac{\mu_c}2\Big]+\Theta\sqrt{\frac2{\mu_c}}\le\frac4{\mu_c}+\Theta\sqrt{\frac2{\mu_c}},
\]
and $\mu_c\ge A_1(\rho)/\chi$ gives the claim.
\end{proof}

\section{Proof of the main theorem}\label{sec:main}

This section proves Theorem~\ref{thm:main}.

\paragraph{Telescoping.} Fix an order $1,\dots,N$ of the cells and a configuration $y^0\in\prod_i\Omega_i$. For a configuration $y$ let $y^{(i)}=(y_1,\dots,y_i,y^0_{i+1},\dots,y^0_N)$, so $y^{(0)}=y^0$ and $y^{(N)}=y$, and put $\mathrm{term}_i(y)=S(y^{(i)})-S(y^{(i-1)})$. Then
\begin{equation}\label{eq:tel}
S(y)=S(y^0)+\sum_{i=1}^N\mathrm{term}_i(y).
\end{equation}
The configurations $y^{(i)}$ and $y^{(i-1)}$ differ only at cell $i$, so $\mathrm{term}_i(y)=g_{i,c}(y_i)-g_{i,c}(y^0_i)$ with $c=c_i(y)$ the configuration on $N(i)$ that equals $y_j$ for $j<i$ and $y^0_j$ for $j>i$. So for fixed $y^0$, $\mathrm{term}_i$ is a function of $y_{P_i}$ with $P_i=\{i\}\cup(N(i)\cap[1,i-1])$, $|P_i|\le D+1$, and
\[
S(y)=S(y^0)+\sum_{i=1}^N\sum_{p\in\Omega_{P_i}}\mathrm{term}_i(p)\,[y_{P_i}=p],\qquad \Omega_{P}=\textstyle\prod_{j\in P}\Omega_j,
\]
a representation by at most $\sum_i|\Omega_{P_i}|\le Ns^{D+1}$ features, exactly one of which is $1$ for each $i$.

\begin{lemma}\label{lem:telcharge}
For every $\rho\ge0$ there is $y^0$ with $\sum_{i=1}^N\Pr[|\mathrm{term}_i(Y)|>\rho]\le2A_1(\rho)$.
\end{lemma}

\begin{proof}
Let $Y'$ be an independent copy of $Y$ and take $y^0=Y'$. Fix $i$. The context $C=c_i(Y)$ takes $Y_j$ on the neighbors $j<i$ and $Y'_j$ on the neighbors $j>i$, so $C$ has the law of $Y_{N(i)}$, and $Y_i$, $Y'_i$ and $C$ are independent (they are functions of disjoint sets of independent coordinates). Given $C=c$, let $J_c$ be a closed window of length $\rho$ with $\Pr[g_{i,c}(Y_i)\in J_c]=q_c$, the largest such probability. If $g_{i,c}(Y_i)$ and $g_{i,c}(Y'_i)$ both lie in $J_c$ then $|\mathrm{term}_i|\le\rho$, so
\[
\Pr\big[|\mathrm{term}_i|>\rho\bigm|C=c\big]\le1-q_c^2\le2(1-q_c).
\]
Averaging over $C$, which has the law of $Y_{N(i)}$, gives $\Pr[|\mathrm{term}_i|>\rho]\le2\E[1-Q_i(\rho)]$. Summing over $i$, the average over $Y'$ of $\sum_i\Pr_Y[|\mathrm{term}_i(Y;Y')|>\rho]$ is at most $2A_1(\rho)$, so some value $y^0$ of $Y'$ does at least as well.
\end{proof}

The next lemma is the rounding step: if $S$ is a constant plus light features with small coefficients plus a few heavy features, and $S$ is spread at the scale of the light coefficients, then $[S\ge\theta]$ agrees, except on an event of small probability, with an integer threshold of ANDs with small weights.

\begin{lemma}\label{lem:guard}
Let $\cF$ be a finite family of features, split into heavy features $\cF_H$ and light features $\cF_L$, with real coefficients $c_F$, and let $c_0\in\R$, $\rho\ge0$, $\varepsilon_1\ge0$ and integers $N,N_c\ge1$ satisfy, for every configuration $y$:
\begin{enumerate}[(i)]
\item $S(y)=c_0+\sum_{F\in\cF}c_FF(y)$;
\item at most $N$ light features are $1$ at $y$, and $|c_F|\le\rho$ for every $F\in\cF_L$;
\end{enumerate}
and suppose moreover that (iii) $\Pr[|\cA(Y)|>N_c]\le\varepsilon_1$, where $\cA(y)$ is the set of heavy features that are $1$ at $y$; and (iv) if $\rho>0$, then $Q(S;\rho/2)\le\varepsilon_1$. Call a set $\cA'\subseteq\cF_H$ \emph{compatible} if its features agree on every common cell, and put $\mathrm{AND}_{\cA'}=\prod_{F\in\cA'}F$ (so $\mathrm{AND}_\emptyset=1$). Then for every $\theta\in\R$ there are integers $\hat w_F$ ($F\in\cF_L$) with $|\hat w_F|\le2N$ and integers $\tilde T(\cA')$ for the compatible sets $\cA'$ of size at most $N_c$, with $|\tilde T(\cA')|\le2^{N_c}(2N^2+1)$, such that
\[
h(y)=\Big[\sum_{F\in\cF_L}\hat w_FF(y)-\sum_{\cA'}\tilde T(\cA')\,\mathrm{AND}_{\cA'}(y)\ge0\Big]
\]
satisfies $\Pr[h(Y)\ne[S(Y)\ge\theta]]\le2\varepsilon_1$.
\end{lemma}

\begin{proof}
For a set $\cA$ of heavy features put $\mathrm{Out}(\cA)=\sum_{F\in\cA}c_F$, and for $y$ put $\mathrm{In}(y)=\sum_{F\in\cF_L}c_FF(y)$, so that $S(y)=c_0+\mathrm{Out}(\cA(y))+\mathrm{In}(y)$ by (i). For every $y$, $\mathrm{AND}_{\cA'}(y)=[\cA'\subseteq\cA(y)]$, and a set that is not compatible has $\mathrm{AND}_{\cA'}\equiv0$, so it may be dropped. Suppose integers $T(\cA)$ are given for all compatible $\cA$ with $|\cA|\le N_c$, and put $\tilde T(\cA')=\sum_{\cA''\subseteq\cA'}(-1)^{|\cA'\setminus\cA''|}T(\cA'')$. By M\"obius inversion, for every $y$ with $|\cA(y)|\le N_c$,
\begin{equation}\label{eq:mob}
\sum_{\cA'}\tilde T(\cA')\,\mathrm{AND}_{\cA'}(y)=\sum_{\cA'\subseteq\cA(y)}\tilde T(\cA')=T(\cA(y)),
\end{equation}
and $|\tilde T(\cA')|\le2^{|\cA'|}\max|T|$.

\emph{Case $\rho=0$.} Then $c_F=0$ for $F\in\cF_L$ and $\mathrm{In}\equiv0$. Put $\hat w_F=0$ and $T(\cA)=[c_0+\mathrm{Out}(\cA)<\theta]\in\{0,1\}$. By~\eqref{eq:mob}, on $\{|\cA(Y)|\le N_c\}$ we have $h=[T(\cA(Y))\le0]=[S\ge\theta]$, so the error is at most $\varepsilon_1$ by (iii), and $|\tilde T|\le2^{N_c}$.

\emph{Case $\rho>0$.} Put $\delta=\rho/2$, $u=\delta/N$, $K_0=2N^2+1$ and $\hat w_F=\mathrm{round}(c_F/u)$ (a nearest integer). Since $|c_F/u|\le\rho N/\delta=2N$, $|\hat w_F|\le2N$. Let $\hat I(y)=\sum_{F\in\cF_L}\hat w_FF(y)$, an integer. By (ii), $|u\hat I-\mathrm{In}|\le Nu/2=\delta/2$, $|\mathrm{In}|\le B:=N\rho$, and $|\hat I|\le2N^2<K_0$. Put $T(\cA)=\min(K_0,\max(-K_0,\lceil x_\cA/u\rceil))$ with $x_\cA=\theta-c_0-\mathrm{Out}(\cA)$. By~\eqref{eq:mob}, on $\{|\cA(Y)|\le N_c\}$ we have $h=[\hat I\ge T(\cA)]$ with $\cA=\cA(Y)$, while $[S\ge\theta]=[\mathrm{In}\ge x_\cA]$. Three cases, which cover every value of $\lceil x_\cA/u\rceil$:
\begin{enumerate}[(a)]
\item $-K_0\le\lceil x_\cA/u\rceil\le K_0$. As $\hat I$ is an integer, $h=[u\hat I\ge x_\cA]$. If $h\ne[\mathrm{In}\ge x_\cA]$ then $x_\cA$ lies between $u\hat I$ and $\mathrm{In}$, so $|S-\theta|=|\mathrm{In}-x_\cA|\le\delta/2$.
\item $\lceil x_\cA/u\rceil>K_0$. Then $x_\cA>K_0u>2N\delta=B\ge\mathrm{In}$, so $[S\ge\theta]=0$; and $T(\cA)=K_0>\hat I$, so $h=0$.
\item $\lceil x_\cA/u\rceil<-K_0$. Then $x_\cA<-K_0u<-B\le\mathrm{In}$, so $[S\ge\theta]=1$; and $T(\cA)=-K_0<\hat I$, so $h=1$.
\end{enumerate}
So $h\ne[S\ge\theta]$ only if $|\cA(Y)|>N_c$ or $S\in[\theta-\delta/2,\theta+\delta/2]$, a window of length $\delta=\rho/2$. By (iii) and (iv) the error is at most $2\varepsilon_1$. Finally $|\tilde T|\le2^{N_c}K_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Anti-concentration at a scale.} By the choice of $\Lambda_1$, if $\rho>0$ and $A_1(\rho)\ge\Lambda_1$ then Lemma~\ref{lem:vertac} gives $Q(S;\rho)\le\Theta\sqrt{2\chi/\Lambda_1}+4\chi/\Lambda_1\le\varepsilon_1/2+\varepsilon_1/2=\varepsilon_1$. Let $\rho_1=\inf\{\rho\ge0:A_1(\rho)<\Lambda_1\}$; the set is not empty, as $A_1(\rho)=0$ for large $\rho$. By the step structure of $A_1$ (Section~\ref{sec:prelim}) the set is an interval $[\rho_1,\infty)$, so $A_1(\rho_1)<\Lambda_1$ and $A_1(\rho)\ge\Lambda_1$ for every $\rho<\rho_1$. If $\rho_1>0$, then $A_1(\rho_1/2)\ge\Lambda_1$ and so $Q(S;\rho_1/2)\le\varepsilon_1$.

\emph{Heavy and light features.} Take $y^0$ from Lemma~\ref{lem:telcharge} at $\rho=\rho_1$ and the features $[y_{P_i}=p]$ of the telescoping representation, with $c_0=S(y^0)$ and coefficients $\mathrm{term}_i(p)$. Call $[y_{P_i}=p]$ heavy if $|\mathrm{term}_i(p)|>\rho_1$ and light otherwise. Exactly one feature per cell is $1$ at each $y$, so at most $N$ light features are $1$, and the number of heavy features that are $1$ at $Y$ is the number of $i$ with $|\mathrm{term}_i(Y)|>\rho_1$. Its expectation is at most $2A_1(\rho_1)<2\Lambda_1$, so by Markov's inequality $\Pr[|\cA(Y)|>N_c]<2\Lambda_1/N_c\le\varepsilon_1$. Lemma~\ref{lem:guard} with $\rho=\rho_1$ applies and gives $h$ with $\Pr[h(Y)\ne[S(Y)\ge\theta]]\le2\varepsilon_1=\varepsilon$.

\emph{Size.} Put $M_0=Ns^{D+1}\ge\sum_i|\Omega_{P_i}|$. The light part has at most $M_0$ features with $|\hat w_F|\le2N$. The nonempty compatible sets of size at most $N_c$ number at most $\sum_{j=1}^{N_c}\binom{M_0}j\le M_0^{N_c}$ (for $M_0\ge2$ use $\binom{M_0}j\le M_0^j/j!$ and $\sum_{j=1}^{n}M_0^{j-n}/j!\le\sum_{j=1}^n2^{j-n}/j!\le1$; for $M_0=1$ the sum is $1$; for $M_0\ge N_c$ even $(eM_0/N_c)^{N_c}$ holds, which we do not need). The term of $\cA'=\emptyset$ is a constant and moves into the threshold. By Lemma~\ref{lem:circ}, $h$ is a MAJ$\circ$MAJ circuit of size at most
\[
2NM_0+2^{N_c}(2N^2+1)M_0^{N_c}\le2N^2s^{D+1}+3\cdot2^{N_c}N^{N_c+2}s^{(D+1)N_c}<2^{N_c+2}N^{N_c+2}s^{(D+1)N_c}.\qedhere
\]
\end{proof}

\begin{remark}
The proof uses only that the cells are independent and that the single-cell differences of $S$ depend on the cell and its neighbors in a graph of maximum degree at most $D$; any function $S$ on a finite product space with this property, for example a sum of functions on the cliques of a graph of maximum degree $D$, is covered.
\end{remark}

\begin{question}\label{q:open}
Do thresholds of local sums of arity $k$ have MAJ$\circ$MAJ $\varepsilon$-approximations of size polynomial in $t$, under every product law on cells of at most two values, with no bound on the interaction degree? Theorem~\ref{thm:hc} answers this when all probabilities are at least a fixed $\alpha>0$, and Theorem~\ref{thm:main} when the interaction degree is bounded. Without a degree bound no bound of $Q(S;\rho)$ in terms of $A_1(\rho)$ alone that tends to $0$ as $A_1(\rho)$ grows can hold: for independent uniform $x_0,\dots,x_m\in\{-1,1\}$ and $S=\sum_{j=1}^m(x_0x_j+x_j)$ we have $S=0$ whenever $x_0=-1$, so $Q(S;\rho)\ge1/2$ for every $\rho\ge0$, while each $x_j$ with $j\ge1$ changes $S$ by $2(x_0+1)\in\{0,4\}$ and so contributes $\E[1-Q_j(\rho)]=1/4$ for $\rho<4$, giving $A_1(\rho)\ge m/4$.
\end{question}

\appendix

\section{Proof of the cubic bound for cells with few values}\label{app:bit}

This appendix proves Theorem~\ref{thm:bit}. Throughout it $s\ge2$, the interaction graph has maximum degree at most $D$, and constant cells ($|\Omega_i|=1$) are dropped. For a set $X$ of cells let $N_2(X)$ be the set of cells at distance at most $2$ from $X$ in $H$; $|N_2(X)|\le|X|(1+D^2)$.

\subsection{Anchored decomposition and monomial activity}

For each cell fix an \emph{anchor} $a_i\in\Omega_i$, a value of largest probability, so $\pi_i(a_i)\ge1/s$ and $\pi_i(a_i)\ge\pi_i(x)$ for every $x$. For $T\subseteq[N]$ and $v\in\prod_{i\in T}(\Omega_i\setminus\{a_i\})$ put
\[
c(T,v)=\sum_{U\subseteq T}(-1)^{|T\setminus U|}S(v_U,a_{[N]\setminus U}).
\]
By M\"obius inversion over subsets of $\act(y)=\{i:y_i\ne a_i\}$, $S(y)=\sum_{T\subseteq\act(y)}c(T,y_T)$, with $c(\emptyset,\cdot)=c_\emptyset=S(a)$. For example, for $T=\{i,j\}$ and $v=(x,x')$, $c(T,v)=S(x,x',a_{[N]\setminus T})-S(x,a_j,a_{[N]\setminus T})-S(a_i,x',a_{[N]\setminus T})+S(a)$, which vanishes when no $V_g$ reads both $i$ and $j$. The map $S\mapsto c$ is linear, and for a single $V_g$ and $T\not\subseteq e(g)$ the terms with $U\ni j$ and $U\not\ni j$, for a fixed $j\in T\setminus e(g)$, cancel; so $c(T,\cdot)\equiv0$ unless $T\subseteq e(g)$ for some $g$. A \emph{monomial} is a pair $m=(T,v)$ with $T\ne\emptyset$ and $c_m=c(T,v)\ne0$; its support $\supp m=T$ is a clique of $H$ of at most $k$ cells; $m$ is \emph{active} at $y$ if $y_T=v$, and $\pi_m=\Pr[Y_T=v]$. Then $S(y)=c_\emptyset+\sum_{m\text{ active at }y}c_m$. Let $\cM$ be the set of monomials; $|\cM|\le\sum_g\sum_{T\subseteq e(g)}(s-1)^{|T|}\le ts^k$. The \emph{monomial activity} is $A(r)=\sum_{m:|c_m|>r}\pi_m$, a non-increasing, right-continuous step function of $r\ge0$.

\begin{lemma}\label{lem:charge}
For every $\rho\ge0$, $A(2^{k-1}\rho)\le c_A\,A_1(\rho)$ with $c_A=s^{D+1}(s+1)^D$.
\end{lemma}

\begin{proof}
Let $m=(T,v)$ with $|c_m|>2^{k-1}\rho$ and fix $i\in T$; then $T\setminus\{i\}\subseteq N(i)$. For $U\subseteq T\setminus\{i\}$ let $\mathrm{env}_U$ be the configuration on $N(i)$ equal to $v_j$ on $U$ and to $a_j$ on $N(i)\setminus U$, and let $d_U$ be the value of $S(v_i,\cdot)-S(a_i,\cdot)$ when $Y_{N(i)}=\mathrm{env}_U$ (it depends only on $Y_{N(i)}$). The monomials that contain $i$ and are active at $(v_i,\mathrm{env}_U)$ are those $(T'\cup\{i\},v_{T'\cup\{i\}})$ with $T'\subseteq U$, so $d_U=\sum_{T'\subseteq U}c(T'\cup\{i\},v_{T'\cup\{i\}})$, and M\"obius inversion gives $c_m=\sum_{U\subseteq T\setminus\{i\}}(-1)^{|T\setminus\{i\}\setminus U|}d_U$. Hence $|d_U|\ge|c_m|/2^{|T|-1}>\rho$ for some $U$. When $Y_{N(i)}=\mathrm{env}_U$, the values of $x\mapsto S(x,Y_{-i})$ at $v_i$ and at $a_i$ are more than $\rho$ apart, so every window of length $\rho$ misses one of them and $1-Q_i(\rho)\ge\min(\pi_i(v_i),\pi_i(a_i))=\pi_i(v_i)$. Since $\Pr[Y_{N(i)}=\mathrm{env}_U]\ge\prod_{j\in T\setminus\{i\}}\pi_j(v_j)\cdot s^{-D}$, we get $\E[1-Q_i(\rho)]\ge s^{-D}\pi_m$. Charge $m$ to the least cell $i$ of its support. A cell $i$ is the least cell of at most $\sum_{T'\subseteq N(i)}s^{|T'|+1}\le s(s+1)^D$ monomials, as their supports are $\{i\}\cup T'$ with $T'\subseteq N(i)$ (counting only non-anchor values gives $(s-1)s^D$, and so $c_A=(s-1)s^{2D}$; any constant depending only on $s$ and $D$ suffices). Summing over $i$ gives the claim.
\end{proof}

\subsection{Parameters, scale and clusters}

\emph{Plan.} By Lemma~\ref{lem:charge}, monomials with large coefficients (outer monomials, defined below) are active rarely in expectation. The active outer monomials form clusters of linked cells; resetting the active clusters to their anchors leaves $S(z)$, the constant $S(a)$ plus a sum of inner monomials with small coefficients, and $S$ is $S(z)$ plus one value per active cluster (Lemma~\ref{lem:cl}). The possible clusters are packed into a bounded number of buckets, each of which, except with small probability, holds at most one active cluster; the possible values of each bucket are sorted into a chain and cut into a bounded number of cells, where every cell with more than one element has small core mass. Replacing the value of each bucket by the least or the largest value of its cell gives $S^-\le S\le S^+$ on the event that clusters are small and each bucket holds at most one active cluster, and Lemma~\ref{lem:dephyb} shows that $S^-$ and $S^+$ rarely lie on opposite sides of a given level. Appendix~A.4 then writes $[S^-\ge\theta]$, up to small error, as an integer threshold of the cell indicators and of the inner monomials with small weights, and Appendix~A.5 expresses it in features and counts them.

Let $\varepsilon_1=\varepsilon/8$, $\chi=D^2+1$, $\Lambda=8\chi c_A\max(\Theta^2/\varepsilon_1^2,1/\varepsilon_1)$, $k_c=\lceil k\Lambda/\varepsilon_1\rceil$, $N_L=k(D+1)2^{D+1}$, $\Lambda_K=\Lambda(k_cN_L)^{k_c}$, $\eta_b=2\varepsilon_1/\Lambda_K$, $\Lambda'=s^{k_cD}\Lambda_K$, $q=\lceil s^{k_c}\Lambda'/\varepsilon_1\rceil$, $m_b=\lfloor3\Lambda_K/\eta_b\rfloor+1$ and $M=m_b(2q+3)$. All depend only on $(k,D,s,\varepsilon)$.

Let $r^*=\inf\{r\ge0:A(r)\le\Lambda\}$; by right-continuity $A(r^*)\le\Lambda$, and $A(r)>\Lambda$ for $0\le r<r^*$. A monomial $m$ is \emph{outer} if $|c_m|>r^*$ and \emph{inner} otherwise; $\sum_{m\text{ outer}}\pi_m=A(r^*)\le\Lambda$. (If $r^*=0$ every monomial is outer.) Two monomials are \emph{linked} if their supports are at $H$-distance at most $1$. A support linked to a set $X$ of cells contains a cell $j\in N[X]$ and, being a clique, lies in $N[j]$; the supports containing $j$ number at most $2^D$, so at most $|X|(D+1)2^D$ supports are linked to $X$; for $|X|\le k$ this is at most $N_L$.

At a configuration $y$ let $\cA(y)$ be the set of active outer monomials. The \emph{active clusters} at $y$ are the sets $K$ that are unions of the supports of the monomials of one link-component of $\cA(y)$; every cell of an active cluster takes a non-anchor value. Let $\cK$ be the set of pairs $(K,v)$ with $|K|\le k_c$ and $v\in\prod_{i\in K}(\Omega_i\setminus\{a_i\})$ such that $K$ is the union of the supports of a link-connected family of outer monomials whose values agree with $v$; put $\pi_{(K,v)}=\Pr[Y_K=v]$. An \emph{element} is a triple $e=(K,v,\tau)$ with $(K,v)\in\cK$ and $\tau\in\prod_{j\in N(K)}\Omega_j$; it is \emph{active} at $y$ if $K$ is an active cluster, $y_K=v$ and $y_{N(K)}=\tau$. Its \emph{value} is $V(K,v,\tau)=S(v,\tau,\cdot)-S(a_K,\tau,\cdot)$, which depends only on $(v,\tau)$ because every $V_g$ reading a cell of $K$ reads only cells of $N[K]$. The same formula defines $V(K,y_K,y_{N(K)})$ for every active cluster.

\begin{lemma}\label{lem:cl}
For every configuration $y$:
\begin{enumerate}[(a)]
\item distinct active clusters are at $H$-distance at least $2$;
\item with $z$ the configuration obtained from $y$ by setting every active cluster to its anchors, $S(y)=S(z)+\sum_KV(K,y_K,y_{N(K)})$, the sum over the active clusters;
\item every monomial active at $z$ is inner, is active at $y$, and meets no active cluster; conversely an inner monomial active at $y$ that meets no active cluster is active at $z$;
\item for an active cluster $K$, the configuration $z(K)$ obtained from $y$ by setting $K$ to its anchors has as its active clusters exactly the other active clusters of $y$, with the same values on $K'$ and $N(K')$, and setting them to their anchors gives $z$;
\item whether $K$ is an active cluster with $y_K=v$ depends only on $y_{N_2(K)}$;
\item $\sum_{(K,v)\in\cK}\pi_{(K,v)}\le\Lambda_K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Cells of $K$ and $K'$ at distance at most $1$ lie in the supports of two linked active outer monomials, which would then lie in one link-component.

(b) Set the clusters to their anchors one at a time. Setting $K$ changes $S$ by the value of $S(y_K,\cdot)-S(a_K,\cdot)$ at the current configuration on $N(K)$; by (a) no other cluster meets $N(K)$, so that configuration is $y_{N(K)}$ throughout, and the change is $V(K,y_K,y_{N(K)})$.

(c) A monomial active at $z$ has non-anchor values on its support, so its support avoids the reset cells and it is active at $y$ with the same values. If it were outer it would be in $\cA(y)$ and its support would lie in an active cluster, which $z$ resets. The converse holds because $z$ and $y$ agree off the clusters.

(d) The monomials active at $z(K)$ are those active at $y$ whose support misses $K$ (as in (c)). An active outer monomial at $y$ whose support meets $K$ is linked to $K$'s component and so lies inside $K$. Hence $\cA(z(K))$ is $\cA(y)$ minus the component of $K$, with the same links; the other clusters, their values and, by (a), their neighborhoods are unchanged.

(e) $K$ is an active cluster with $y_K=v$ if and only if three conditions hold: (1) $y_K=v$; (2) the outer monomials with support in $K$ whose values agree with $v$ are link-connected with union $K$; (3) no outer monomial whose support is not contained in $K$ and is linked to $K$ is active. Such a monomial has support in $N[j]$ for some $j\in N[K]$, hence in $N_2(K)$, and its activity depends on $y_{N_2(K)}$.

(f) A pair $(K,v)\in\cK$ is reached by a sequence $m_1,\dots,m_r$ of outer monomials with values agreeing with $v$, where $m_1$ is any member of the family and each $m_j$ ($j\ge2$) is linked to the union of the earlier supports and adds a new cell (a breadth-first order of the family, keeping only the monomials that add a cell). So $r\le k_c$, and at each step there are at most $k_cN_L$ supports to choose, as the earlier supports cover at most $k_c$ cells. Each step therefore multiplies the bound by at most $k_cN_L$ (the choice of the next support) times the sum of the probabilities of the values of its new cells, which is at most $1$. Since $\pi_{(K,v)}=\pi_{m_1}\prod_{i\in K\setminus\supp m_1}\pi_i(v_i)$, summing first over the values of the new cells of the last step, then of the step before, and so on, gives $\sum_{(K,v)\in\cK}\pi_{(K,v)}\le\sum_{m_1\text{ outer}}\pi_{m_1}\sum_{r=1}^{k_c}(k_cN_L)^{r-1}\le\Lambda(k_cN_L)^{k_c}$, using $k_cN_L\ge2$.
\end{proof}

\subsection{Buckets, cells and the hybrid bound}

Let $G_{\mathrm{size}}$ be the event that every active cluster has at most $k_c$ cells. A cluster with more than $k_c$ cells contains more than $k_c/k$ active outer monomials, and $\E|\cA(Y)|\le\Lambda$, so $\Pr[\neg G_{\mathrm{size}}]\le k\Lambda/k_c\le\varepsilon_1$. On $G_{\mathrm{size}}$ every active cluster $K$ gives a pair $(K,Y_K)\in\cK$.

\emph{Buckets.} Each pair of $\cK$ with $\pi_{(K,v)}>\eta_b$ forms a bucket by itself (at most $\Lambda_K/\eta_b$ of them); the others are packed first-fit, in any order, into buckets of total mass at most $\eta_b$; at most one of these has mass at most $\eta_b/2$, so there are fewer than $2\Lambda_K/\eta_b+1$ of them. So there are at most $m_b$ buckets; let $\mathrm{cm}_b=\sum_{(K,v)\in b}\pi_{(K,v)}$. Let $G_2$ be the event that each bucket contains at most one pair that is an active cluster with its values. Two distinct active clusters are disjoint, so for distinct pairs $(K,v),(K',v')$ of one light bucket the probability that both are active clusters is at most $\pi_{(K,v)}\pi_{(K',v')}$ if $K\cap K'=\emptyset$ and $0$ otherwise. Hence $\Pr[\neg G_2]\le\sum_b\mathrm{cm}_b^2/2\le\eta_b\Lambda_K/2=\varepsilon_1$, the sum over the light buckets. Let $G=G_{\mathrm{size}}\cap G_2$; $\Pr[\neg G]\le2\varepsilon_1$.

\emph{Chains and cells.} The chain of bucket $b$ consists of a symbol $\mathrm{none}$, of value $0$, and the elements $(K,v,\tau)$ with $(K,v)\in b$, ordered by value (ties in any fixed order). Each element carries the \emph{core mass} $\pi_{(K,v)}$; since $|N(K)|\le|K|D$, there are at most $s^{k_cD}$ elements per pair, so the chain's total core mass is $\mathrm{cm}'_b\le s^{k_cD}\mathrm{cm}_b$, and $\sum_b\mathrm{cm}'_b\le\Lambda'$. Cut each chain into \emph{cells}: $\{\mathrm{none}\}$ alone; the elements of negative value, and separately those of non-negative value, into consecutive runs, cut greedily in increasing order of value: a run is closed when adding the next element would make its core mass exceed $\mathrm{cm}'_b/q$ (so an element of larger core mass forms a cell alone). Any two consecutive runs on one side have total core mass more than $\mathrm{cm}'_b/q$, so each chain has at most $2q+3$ cells (a finer count of the disjoint pairs of consecutive runs gives $2q+1$), and there are at most $M$ cells in all. For a cell $C$ let $\mathrm{lo}(C)$ and $\mathrm{hi}(C)$ be its least and largest values. On $G$ let $X_b$ be the active element of bucket $b$, or $\mathrm{none}$, and $C(X_b)$ its cell. Put
\[
S^-=S(z)+\sum_b\mathrm{lo}(C(X_b)),\qquad S^+=S(z)+\sum_b\mathrm{hi}(C(X_b)).
\]
On $G$, Lemma~\ref{lem:cl}(b) gives $S^-\le S\le S^+$.

\begin{lemma}\label{lem:dephyb}
For every $y_0\in\R$, $\Pr[G,\ S^-<y_0\le S^+]\le s^{k_c}\Lambda'/q\le\varepsilon_1$, and the same bound holds for $\Pr[G,\ S^-\le y_0<S^+]$.
\end{lemma}

\begin{proof}
Number the buckets $1,\dots,m$. On $G$ put $V_j=S(z)+\sum_{b\le j}\mathrm{hi}(C(X_b))+\sum_{b>j}\mathrm{lo}(C(X_b))$, so $S^-=V_0\le V_1\le\dots\le V_m=S^+$ and $\{S^-<y_0\le S^+\}\subseteq\bigcup_j\{V_{j-1}<y_0\le V_j\}$. With $R_j=V_j-\mathrm{hi}(C(X_j))$, the $j$-th event says $y_0-R_j\in(\mathrm{lo}(C_j),\mathrm{hi}(C_j)]$ for $C_j=C(X_j)$; this requires $\mathrm{lo}(C_j)<\mathrm{hi}(C_j)$, so $C_j$ has at least two elements and core mass at most $\mathrm{cm}'_j/q$.

For any configuration $w$ let $X_b(w)$ be the active element of bucket $b$ at $w$ if there is exactly one, and $\mathrm{none}$ otherwise, and put $H_j(w)=S(z(w))+\sum_{b<j}\mathrm{hi}(C(X_b(w)))+\sum_{b>j}\mathrm{lo}(C(X_b(w)))$, where $z(w)$ resets every active cluster of $w$. Fix an element $e=(K,v,\tau)$ of chain $j$ in a cell $C$ with at least two elements. On $G\cap\{X_j=e\}$, Lemma~\ref{lem:cl}(d) shows that $z(K)$ has the same active clusters as $y$ except $K$, with the same elements, and that $z(z(K))=z$; so $R_j(y)=H_j(z(K))$. Hence
\[
\Pr\big[G,\ X_j=e,\ y_0-R_j\in(\mathrm{lo}(C),\mathrm{hi}(C)]\big]\le\Pr\big[Y_K=v,\ E_e(z(K))\big],
\]
where $E_e(w)$ is the event that $w_{N(K)}=\tau$ and $y_0-H_j(w)\in(\mathrm{lo}(C),\mathrm{hi}(C)]$. The configuration $z(K)=(a_K,Y_{-K})$ is a function of $Y_{-K}$, hence independent of $Y_K$, and its law is that of $Y$ conditioned on $Y_K=a_K$. So the right side equals $\pi_{(K,v)}\Pr[E_e(Y)\mid Y_K=a_K]\le\pi_{(K,v)}s^{|K|}\Pr[E_e(Y)]$, as $\Pr[Y_K=a_K]\ge s^{-|K|}$. Summing over the elements of the cells of chain $j$ with at least two elements,
\[
\Pr[G,\ \text{step }j]\le s^{k_c}\,\E\Big[\sum_C\big[y_0-H_j(Y)\in(\mathrm{lo}(C),\mathrm{hi}(C)]\big]\sum_{(K,v,\tau)\in C}\pi_{(K,v)}[Y_{N(K)}=\tau]\Big].
\]
For fixed $Y$, at most one $\tau$ matches for each $(K,v)$, so the inner sum is at most the core mass of $C$, which is at most $\mathrm{cm}'_j/q$; and the ranges $(\mathrm{lo}(C),\mathrm{hi}(C)]$ of distinct cells of one chain are disjoint, so at most one term of the outer sum is nonzero. So $\Pr[G,\ \text{step }j]\le s^{k_c}\mathrm{cm}'_j/q$, and summing over $j$ gives $s^{k_c}\Lambda'/q\le\varepsilon_1$ by the choice of $q$. The second bound is proved in the same way with the events $V_{j-1}\le y_0<V_j$ and the ranges $[\mathrm{lo}(C),\mathrm{hi}(C))$.
\end{proof}

\begin{corollary}\label{cor:propP}
For every closed interval $J$ of length $L$, $\Pr[G,\ S^-\in J]\le Q(S;L)+\varepsilon_1$.
\end{corollary}

\begin{proof}
If $S^-\in J=[x,x+L]$ and $S\notin J$, then $S>x+L$ because $S\ge S^-\ge x$; so $S^-\le x+L<S\le S^+$, and Lemma~\ref{lem:dephyb} (second form, $y_0=x+L$) bounds the probability of this on $G$ by $\varepsilon_1$.
\end{proof}

\subsection{The threshold}

For a cell $C$ (of any chain) let $\zeta_C$ be $1$ if $X_b\in C$ and $C\ne\{\mathrm{none}\}$, where $b$ is the bucket of $C$, and $0$ otherwise; set the coordinates of the $\{\mathrm{none}\}$ cells to $0$, so $\zeta\in\{0,1\}^M$ (cells beyond the actual number are padded with zero coordinates). On $G$, $S^-=S(z)+\sum_C\mathrm{lo}(C)\zeta_C$, since $\mathrm{lo}(\{\mathrm{none}\})=0$.

\emph{Case $r^*=0$.} Every monomial is outer, so by Lemma~\ref{lem:cl}(c) $S(z)=c_\emptyset$. Let $F'(\zeta)=[\sum_C\mathrm{lo}(C)\zeta_C\ge\theta-c_\emptyset]$, a threshold function on $\{0,1\}^M$. On $G$, $[S\ge\theta]\ne F'(\zeta)$ only if $S^-<\theta\le S$, which has probability at most $\varepsilon_1$ by Lemma~\ref{lem:dephyb}. By the theorem of Muroga, Toda and Takasu~\cite{MTT61}, $F'=[\sum_CV_C\zeta_C\ge\Theta_0]$ on all of $\{0,1\}^M$ for integers with $|V_C|,|\Theta_0|\le(M+1)^{(M+1)/2}$. The error is at most $\Pr[\neg G]+\varepsilon_1\le3\varepsilon_1$.

\emph{Case $r^*>0$: anti-concentration.} Put $\ell=r^*/2^k$. As $r^*/2<r^*$, $A(r^*/2)>\Lambda$, and Lemma~\ref{lem:charge} at $\rho=\ell$ gives $A_1(\ell)>\Lambda/c_A$. Lemma~\ref{lem:vertac} and the choice of $\Lambda$ give $Q(S;\ell)\le\Theta\sqrt{2\chi c_A/\Lambda}+4\chi c_A/\Lambda\le\varepsilon_1$.

\emph{Split.} On $G$, $S^--\theta=I_0+\sigma(\zeta)$ with $I_0=S(z)-c_\emptyset=\sum_{m\text{ inner, active at }z}c_m$ (Lemma~\ref{lem:cl}(c)) and $\sigma(\zeta)=\sum_C\mathrm{lo}(C)\zeta_C+c_\emptyset-\theta$. Always $|I_0|\le B:=\sum_{m\text{ inner}}|c_m|\le|\cM|\,r^*$.

\emph{Small weights for the cell part.} Let $\delta=\ell/8$, $K_T=\lceil B/\delta\rceil+1$ and $\kappa(\zeta)=\lfloor\sigma(\zeta)/\delta\rfloor$. Consider the polyhedron of $(a,\beta)\in\R^{M}\times\R$ given, for each $\zeta\in\{0,1\}^M$, by $\kappa(\zeta)-1\le a\cdot\zeta-\beta\le\kappa(\zeta)+1$ if $|\kappa(\zeta)|\le K_T$, by $a\cdot\zeta-\beta\ge K_T$ if $\kappa(\zeta)>K_T$, and by $a\cdot\zeta-\beta\le-K_T$ if $\kappa(\zeta)<-K_T$. It contains the point with $a_C=\mathrm{lo}(C)/\delta$ and $\beta=(\theta-c_\emptyset)/\delta$. Its rows $\pm(\zeta,-1)$ have entries in $\{0,\pm1\}$, the rows of $\zeta=0$ and of the unit vectors give full column rank, and its right sides are integers of absolute value at most $K_T+1$. The polyhedron is nonempty and its constraint matrix has full column rank, so it has a vertex, and by Cramer's rule and Hadamard's inequality (applied to the columns) such a vertex has the form $a^*=\nu/D_T$, $\beta^*=\nu_0/D_T$ with integers $1\le|D_T|\le(M+1)^{(M+1)/2}$ and $|\nu_C|,|\nu_0|\le(K_T+1)(M+1)^{(M+1)/2}$. Put $\sigma'(\zeta)=\delta(a^*\cdot\zeta-\beta^*)$. Where $|\kappa(\zeta)|\le K_T$, $|\sigma'-\sigma|<2\delta$; elsewhere $\sigma$ and $\sigma'$ have the same sign and absolute values at least $K_T\delta\ge B+\delta$.

Let $F''=[I_0+\sigma'(\zeta)\ge0]$. Where $|\kappa(\zeta)|\le K_T$, $F''\ne[S^-\ge\theta]$ forces $|S^--\theta|<2\delta$; elsewhere $|I_0|\le B<|\sigma|,|\sigma'|$ and the two agree.

\emph{Rounding the inner part.} Let $N_u=\lceil2|\cM|/|D_T|\rceil$ and $u=\delta/(|D_T|N_u)\le\delta/(2|\cM|)$. For inner $m$ let $\hat w_m=\mathrm{round}(c_m/u)$ and $\hat I=\sum_{m\text{ inner, active at }z}\hat w_m$; then $|u\hat I-I_0|\le|\cM|u/2\le\delta/4$. Since $\sigma'/u=\pm N_u(\nu\cdot\zeta-\nu_0)$ (the sign of $D_T$),
\[
h=\big[\hat I\pm N_u(\nu\cdot\zeta-\nu_0)\ge0\big]=[u\hat I+\sigma'(\zeta)\ge0]
\]
is an integer threshold. If $h\ne F''$ then $|I_0+\sigma'|\le\delta/4$, which is impossible where $|\kappa|>K_T$ (there $|I_0+\sigma'|\ge\delta$) and elsewhere gives $|S^--\theta|<2.25\delta$.

\emph{Error.} $\Pr[h\ne[S\ge\theta]]\le\Pr[\neg G]+\Pr[G,\,S^-<\theta\le S^+]+\Pr[G,\,|S^--\theta|\le2\delta]+\Pr[G,\,|S^--\theta|\le2.25\delta]$. By Lemma~\ref{lem:dephyb}, Corollary~\ref{cor:propP} with $L=4\delta$ and $L=4.5\delta$ (both at most $\ell$), and $Q(S;\ell)\le\varepsilon_1$, this is at most $2\varepsilon_1+\varepsilon_1+2\varepsilon_1+2\varepsilon_1=7\varepsilon_1<\varepsilon$. (The event of the second term lies inside that of the third, so $5\varepsilon_1$ would do.)

\subsection{The circuit}

\emph{Element indicators.} By Lemma~\ref{lem:cl}(e), the indicator that the element $(K,v,\tau)$ is active is a sum of indicators $[Y_K=v,\ Y_{N_2(K)\setminus K}=\psi]$ over the configurations $\psi$ on $N_2(K)\setminus K$ that agree with $\tau$ on $N(K)$ and make $K$ an active cluster: a sum of at most $s^{k_c(1+D^2)}$ features. On $G$, $\zeta_C$ is the sum of the indicators of the elements of $C$ (for $C\ne\{\mathrm{none}\}$).

\emph{The inner sum in terms of $y$.} For an element $e=(K,v,\tau)$ let $\hat\iota_e$ be the sum of $\hat w_m$ over the inner monomials $m$ whose support meets $K$ and that are active at $(v,\tau)$ (their supports lie in $N[K]$). On $G_{\mathrm{size}}$, an inner monomial active at $y$ meets at most one active cluster (its support is a clique, and clusters are at distance at least $2$), and by Lemma~\ref{lem:cl}(c) it is active at $z$ if and only if it meets none; so
\[
\hat I=\sum_{m\text{ inner}}\hat w_m[m\text{ active at }y]-\sum_e\hat\iota_e[e\text{ active}].
\]
\emph{Size.} Substituting these expressions into $h$ writes it, on $G$, as an integer threshold of features. There are at most $|\cM|\le ts^k$ inner monomials, and $|\cK|\le|\cM|(k_cN_L)^{k_c}s^{k_c}$ pairs (a pair is determined by the sequence of Lemma~\ref{lem:cl}(f) and the values of its new cells), each with at most $s^{k_cD}$ elements and $s^{k_c(1+D^2)}$ features per element: $O(t)$ features, with constants depending on $(k,D,s,\varepsilon)$. The coefficients are at most $|\hat w_m|\le r^*/u+1\le2^{k+3}(2|\cM|+|D_T|)+1$, $|\hat\iota_e|\le2^{(D+1)k_c}\max_m|\hat w_m|$, and $N_u|\nu_C|\le(2|\cM|+1)(2^{k+3}|\cM|+3)(M+1)^{(M+1)/2}$, so each is $O(t^2)$. The sum of the absolute values of the coefficients is $O(t^3)$, and Lemma~\ref{lem:circ} gives a MAJ$\circ$MAJ circuit of size at most $C(k,D,s,\varepsilon)\,t^3$. In the case $r^*=0$ the same substitution into $F'$ gives coefficients bounded by $(M+1)^{(M+1)/2}$ and the size is $O(t)$. This proves Theorem~\ref{thm:bit}.

For fixed $(k,D,s)$, $\Lambda$ is between two positive constant multiples of $\varepsilon^{-2}$, $k_c$ between two positive constant multiples of $\varepsilon^{-3}$, and $\log M=O(\varepsilon^{-3}\log(1/\varepsilon))$, so $\log C=\exp(O(\varepsilon^{-3}\log(1/\varepsilon)))$, through the factor $(M+1)^{(M+1)/2}$.

\section{Proof of the quadratic bound when atoms are bounded below}\label{app:hc}

This appendix proves Theorem~\ref{thm:hc}. Throughout it every element of every support has probability at least $\alpha\le1/2$ (cells with one value are dropped).

\paragraph{Efron--Stein decomposition.} Every function $h$ of the cells in a set $F$ has a unique decomposition $h=\sum_{T\subseteq F}h_T$ in which $h_T$ depends only on $Y_T$ and $\E[h_T\mid Y_{T\setminus\{i\}}]=0$ for $i\in T$; the $h_T$ are orthogonal. Its degree is $\max\{|T|:h_T\ne0\}$ ($0$ if $h$ is constant); $\Var h=\sum_{T\ne\emptyset}\|h_T\|_2^2$; $L_jh=\sum_{T\ni j}h_T=h-\E_{Y_j}h$; $\Inf_j(h)=\|L_jh\|_2^2$; and $\Var h\le\sum_j\Inf_j(h)=\sum_T|T|\,\|h_T\|_2^2\le\deg h\cdot\Var h$. The sum $S$ has degree at most $k$, as each $V_g$ has its components on subsets of $e(g)$, and so does every restriction of $S$ obtained by fixing some cells. A function $h$ with $\Var h>0$ is \emph{$\tau$-regular} if $\max_j\Inf_j(h)\le\tau\Var h$.

\paragraph{Outside tools.} (HC)~\cite[Thm.~10.21]{OD14}: if $\deg F\le d$ then $\E F^4\le\kappa_d(\E F^2)^2$ with $\kappa_d=(9/\alpha)^d$. (PZ) Paley--Zygmund: if $X\ge0$, $\E X^2\le\kappa(\E X)^2$ and $0\le\lambda<1$, then $\Pr[X\ge\lambda\E X]\ge(1-\lambda)^2/\kappa$. (INV)~\cite[Thm.~3.19, eq.~(30), Hypothesis~3]{MOO10}: if $\Var h=1$, $\deg h\le d$ and $\Inf_j(h)\le\tau$ for all $j$, then $\sup_x|\Pr[h(Y)\le x]-\Pr[h(G)\le x]|\le C_{\mathrm{MOO}}\,d\,\eta^{1/(3d+1)}$ with $\eta=(10\alpha^{-1/2})^d\tau^{1/2}$, where $h(G)$ is the corresponding multilinear polynomial in Gaussian variables and $C_{\mathrm{MOO}}\ge1$ is absolute. (CW)~\cite[Cor.~3.23]{MOO10} (Carbery--Wright): if $\Var h(G)=1$ and $\deg h\le d$ then $\Pr[|h(G)-x|\le\gamma]\le C_{\mathrm{CW}}\,d\,\gamma^{1/d}$ for all $x$ and $\gamma>0$, with $C_{\mathrm{CW}}\ge1$ absolute. Together, as $\Pr[x-\gamma\le h\le x+\gamma]$ is a difference of two distribution functions (the strict one by a limit):

\begin{lemma}\label{lem:ach3}
If $\deg h\le d$, $\Var h=1$ and $h$ is $\tau$-regular, then $\Pr[|h(Y)-x|\le\gamma]\le C_{\mathrm{CW}}d\gamma^{1/d}+2C_{\mathrm{MOO}}d\,\big((10\alpha^{-1/2})^d\tau^{1/2}\big)^{1/(3d+1)}$ for all $x$ and $\gamma>0$.
\end{lemma}

\begin{lemma}[regularity on product spaces]\label{lem:regprod}
Let $d\ge1$, let $h$ have degree at most $d$, let $\theta\in\R$, $\tau_r\in(0,1]$, $\varepsilon_c\in(0,1/2]$, $\varepsilon_f\in(0,1)$, and put $\kappa=(9/\alpha)^d$, $\tau=\tau_r^2/(32d^2\kappa^2)$, $L=\lceil\tau^{-1}\ln(256\kappa d/(9\varepsilon_c))\rceil$, $R=\lceil8\kappa\ln(1/\varepsilon_f)\rceil$. Call a restriction $h_\rho$ (some cells fixed) \emph{good} if it is constant, or $\tau_r$-regular, or satisfies $\Pr_z[[h_\rho(z)\ge\theta]\ne b]\le\varepsilon_c$ for some $b\in\{0,1\}$, over the free cells $z$. Then there is a decision tree over the cells, of depth at most $RL$, whose leaf $\rho$ reached by $Y$ has $h_\rho$ good except with probability at most $\varepsilon_f$.
\end{lemma}

\begin{proof}
\emph{One round.} Suppose $h$ (degree at most $d$) is not good. Order the cells $j_1,j_2,\dots$ by non-increasing influence, $I_m=\Inf_{j_m}(h)$ ($I_m=0$ past the last cell), and let $c$ be the least $i\ge0$ with $I_{i+1}\le\tau\sum_{m>i}I_m$. For a set $H$ of cells and $\rho\sim\pi_H$, write $z$ for the free cells. (F1) For $j\notin H$, $g_j(\rho):=\Inf_j(h_\rho)=\E_z[(L_jh)(\rho,z)^2]$, so $\E g_j=I(j):=\Inf_j(h)$ and, by Jensen's inequality and (HC), $\E g_j^2\le\E(L_jh)^4\le\kappa I(j)^2$. (F2) $\E_\rho\Var h_\rho=\sum_{T\not\subseteq H}\|h_T\|_2^2\le\sum_{j\notin H}I(j)$. (F3) $m(\rho):=\E_zh(\rho,z)=\sum_{T\subseteq H}h_T(\rho)$ has degree at most $d$ and $\Var m=\Var h-\sum_{T\not\subseteq H}\|h_T\|_2^2$.

\emph{Case A: $c\le L$.} Let $H=\{j_1,\dots,j_c\}$ and $T_A=\sum_{m>c}I_m$. If $T_A=0$, every $h_\rho$ is constant by (F2). Otherwise every $j\notin H$ has $I(j)\le\tau T_A$. Let $G(\rho)=\sum_{j\notin H}g_j(\rho)$; then $\E G=T_A$, and by Jensen's and Minkowski's inequalities and (HC), $\E G^2\le\E[(\sum_{j\notin H}(L_jh)^2)^2]\le(\sum_j\|L_jh\|_4^2)^2\le\kappa T_A^2$. By (PZ), $\Pr[G\ge T_A/2]\ge1/(4\kappa)$. With $\tau'=\tau_r/(2d)$, by (F1) and Markov's inequality applied to $g_j^2$, $\Pr[\exists j\notin H:g_j>\tau'T_A]\le\sum_j\kappa I(j)^2/(\tau'T_A)^2\le\kappa\tau/\tau'^2=1/(8\kappa)$. So with probability at least $1/(8\kappa)$, $\Var h_\rho\ge G/d\ge T_A/(2d)>0$ and $\max_j\Inf_j(h_\rho)\le\tau'T_A\le\tau_r\Var h_\rho$: $h_\rho$ is $\tau_r$-regular.

\emph{Case B: $c>L$.} Let $H=\{j_1,\dots,j_L\}$. For $i<L$, $I_{i+1}>\tau\sum_{m>i}I_m$, so $T_B:=\sum_{m>L}I_m\le(1-\tau)^L\sum_mI_m\le(1-\tau)^Ld\Var h$, and the choice of $L$ gives $(256\kappa d/9)(1-\tau)^L\le\varepsilon_c$, so $T_B\le\Var h/2$. As $h$ is not constant, $\Var h>0$, and by (F3), $\E(m-\theta)^2\ge\Var m\ge\Var h-T_B\ge\Var h/2$. By (PZ) applied to $X=(m-\theta)^2$ (and (HC) for $m-\theta$), $\Pr[|m(\rho)-\theta|\ge\sqrt{\Var h/8}]\ge9/(16\kappa)$; by (F2) and Markov's inequality, $\Pr[\Var h_\rho>(32\kappa/9)T_B]\le9/(32\kappa)$. So with probability at least $9/(32\kappa)\ge1/(8\kappa)$ both $|m(\rho)-\theta|\ge\sqrt{\Var h/8}$ and $\Var h_\rho\le(32\kappa/9)T_B$ hold. Then, with $b=[m(\rho)\ge\theta]$, a disagreement $[h_\rho\ge\theta]\ne b$ forces $|h_\rho-m(\rho)|\ge|m(\rho)-\theta|$, and by Chebyshev's inequality its probability is at most $(32\kappa/9)T_B\cdot8/\Var h\le(256\kappa d/9)(1-\tau)^L\le\varepsilon_c$.

\emph{The tree.} Grow the tree from the root: a node whose function is good is a leaf; a node that is not good and is at round $r<R$ queries the cells $H$ of the round, one after another; a node that is not good at round $R$ is a failed leaf. The cells are independent, so the values queried in a round have law $\pi_H$ whatever the path. By the round, conditioned on reaching a node that is not good at round $r<R$, the node reached at the end of the round is good with probability at least $1/(8\kappa)$; so the failure probability is at most $(1-1/(8\kappa))^R\le\varepsilon_f$.
\end{proof}

\begin{lemma}[rounding at a leaf]\label{lem:leafround}
Let $h=\sum_Th_T$ be a restriction of $S$ to its free cells, of degree at most $k$, with $\sigma^2=\Var h>0$, and let $\theta\in\R$, $\gamma\in(0,1]$. Let $\cT$ be the set of nonempty $T$ with $h_T\ne0$; every such $T$ lies in some $e(g)$, so $|\cT|\le t_1:=t(2^k-1)$. Put $g_r=2\gamma\sigma/t_1$, $R_T(p)=\mathrm{round}(h_T(p)/g_r)$ for $p\in\Omega_T$, $\vartheta_\ell=\lceil(\theta-h_\emptyset)/g_r\rceil$ and $\tilde f=[\sum_{T\in\cT}R_T(Y_T)\ge\vartheta_\ell]$. Then $\sum_{T,p}|R_T(p)|\le t_1^2\alpha^{-3k/2}/\gamma$, and $\tilde f\ne[h\ge\theta]$ only if $|h-\theta|\le\gamma\sigma$.
\end{lemma}

\begin{proof}
$\|h_T\|_2^2\ge\alpha^{|T|}h_T(p)^2$ and $\|h_T\|_2\le\sigma$, so $|h_T(p)|\le\sigma\alpha^{-k/2}$. A nearest integer $r$ to $x$ has $|r|\le2|x|$, so $|R_T(p)|\le t_1\alpha^{-k/2}/\gamma$; each $T$ has at most $\alpha^{-k}$ values $p$, which gives the sum. The function $\tilde h=h_\emptyset+g_r\sum_TR_T$ satisfies $|h-\tilde h|\le t_1g_r/2=\gamma\sigma$, and since $\sum_TR_T$ is an integer, $\tilde f=[\tilde h\ge\theta]$.
\end{proof}

\begin{lemma}[merging a tree]\label{lem:treemerge}
Let a decision tree over the cells have at most $M_\ell$ leaves, and at each leaf $\ell$ let $P_\ell=\sum_ja_{\ell,j}A_{\ell,j}$ with integers $a_{\ell,j}$, $\sum_j|a_{\ell,j}|\le W$, ANDs of literals $A_{\ell,j}$, and an integer $\vartheta_\ell$. Then $F=[P_{\ell(Y)}\ge\vartheta_{\ell(Y)}]$ is computed on the support by a MAJ$\circ$MAJ circuit of size at most $M_\ell(2W+2)$ (in fact $M_\ell(2W+1)$).
\end{lemma}

\begin{proof}
Replacing $\vartheta_\ell$ by its nearest point in $[-\lfloor W\rfloor-1,\lfloor W\rfloor+1]$ changes no leaf decision, as $|P_\ell|\le\lfloor W\rfloor$. Let $\mathrm{path}_\ell$ be the AND of the conditions $[Y_i=\text{branch value}]$ along the path to $\ell$; on the support exactly one $\mathrm{path}_\ell$ is $1$. So $F=[\sum_\ell(\sum_ja_{\ell,j}\,\mathrm{path}_\ell\wedge A_{\ell,j}-\vartheta_\ell\,\mathrm{path}_\ell)\ge0]$, an integer combination of ANDs with total weight at most $M_\ell(2W+1)$; apply Lemma~\ref{lem:circ}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hc}]
Put
\[
\kappa=(9/\alpha)^k,\qquad\gamma=\Big(\frac{\varepsilon}{6C_{\mathrm{CW}}k}\Big)^k,
\]
\[
\tau_r=\Big(\frac{\varepsilon}{12C_{\mathrm{MOO}}k}\Big)^{2(3k+1)}\Big(\frac{\alpha}{100}\Big)^k,\qquad\tau=\frac{\tau_r^2}{32k^2\kappa^2},
\]
\[
L=\Big\lceil\tau^{-1}\ln\frac{256\kappa k}{3\varepsilon}\Big\rceil,\qquad R=\Big\lceil8\kappa\ln\frac3\varepsilon\Big\rceil,\qquad K^*=RL
\]
and
\[
C^*=\alpha^{-K^*}\big(2^{2k+1}\alpha^{-3k/2}/\gamma+2\big).
\]
Apply Lemma~\ref{lem:regprod} to $h=S$ with $d=k$, this $\tau_r$, $\varepsilon_c=\varepsilon/3$ and $\varepsilon_f=\varepsilon/3$ (its $L$ and $R$ are the ones displayed). At a constant leaf output $[h_\rho\ge\theta]$; at a leaf with $\Pr_z[[h_\rho\ge\theta]\ne b]\le\varepsilon/3$ output $b$; at a failed leaf output $0$; at a $\tau_r$-regular leaf output $\tilde f$ of Lemma~\ref{lem:leafround}. By Lemma~\ref{lem:ach3} applied to $h_\rho/\sigma_\rho$, which has variance $1$ and is $\tau_r$-regular, the regular leaves err with conditional probability at most $C_{\mathrm{CW}}k\gamma^{1/k}+2C_{\mathrm{MOO}}k((10\alpha^{-1/2})^k\tau_r^{1/2})^{1/(3k+1)}=\varepsilon/6+\varepsilon/6$, because $(10\alpha^{-1/2})^k(\alpha/100)^{k/2}=1$. The total error is at most $\varepsilon/3+\varepsilon/3+\varepsilon/3=\varepsilon$. The tree has depth at most $K^*$ and each cell at most $1/\alpha$ values, so at most $\alpha^{-K^*}$ leaves; each leaf has weight at most $W=t_1^2\alpha^{-3k/2}/\gamma\le t^22^{2k}\alpha^{-3k/2}/\gamma$. Lemma~\ref{lem:treemerge} gives a circuit of size at most $\alpha^{-K^*}(2W+2)\le C^*t^2$.
\end{proof}

Since $K^*\ge L\ge32k^2\kappa^2/\tau_r^2$ and $\kappa=(9/\alpha)^k$, $K^*$ is at least $(9/\alpha)^{2k}$ times a factor $\tau_r^{-2}\ge(100/\alpha)^{2k}$, so $\log_2C^*\ge K^*\log_2(1/\alpha)\ge(9/\alpha)^{3k}$ for $\alpha\le1/2$.

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved Theorems~\ref{thm:main}, \ref{thm:bit} and~\ref{thm:hc}; separate Claude Opus 5.5 agents re-derived the proofs; Claude Sonnet 5.5 agents checked parts of the proofs, read the note for readability and helped search the literature. OpenAI models, through the Codex command-line tool, checked the proofs; the repairs they found are applied. A Google Gemini model read the note; each point it raised was checked at its line, and the confirmed ones were applied. These checks are not peer review.

\end{document}